\documentclass[12pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=5.55in,textheight=8.08in,centering,headheight=15pt,headsep=19pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{navy}{RGB}{15,62,89}
\definecolor{teal}{RGB}{10,83,81}
\usepackage[unicode,colorlinks=true,linkcolor=navy,citecolor=teal,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Prescribed point counts for locally isomorphic varieties with isomorphic integral Chow motives},pdfauthor={},pdfsubject={Arithmetic geometry and integral finite correspondences},pdfkeywords={Rational points, integral Chow motives, local isomorphism, finite correspondences}}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\et}{\mathrm{\acute et}}

\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\scrS}{\mathcal S}
\newcommand{\scrE}{\mathcal E}

\newcommand{\Grj}{\operatorname{Gr}(j,n)}
\newcommand{\can}{\omega}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Cor}{Cor}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\Emb}{Emb}

\DeclareMathOperator{\Nrd}{Nrd}

\DeclareMathOperator{\FEt}{FEt}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\allowdisplaybreaks[2]
\title[Prescribed point counts and integral Chow motives]{Prescribed point counts for\\ locally isomorphic varieties with\\ isomorphic integral Chow motives}
\date{}
\begin{document}
\begin{abstract}
Given a degree bound and a finite list of nonnegative integers, we construct smooth projective varieties over a number field with those exact point counts over every extension within the bound. They are locally isomorphic at every place and are isomorphic by integral finite correspondences, hence have isomorphic integral Chow motives. These comparisons extend naturally to all finite \'etale covers pulled back from a common base, and every finite \'etale cover arises this way. The varieties have ample canonical bundle, index one and nonempty \'etale Brauer--Manin set.

Over a rational function field we prescribe bounded-degree residue fields with multiplicities on generic fibres, while every closed parameter lifts over its residue field. We realize the families by enlarging marked linear spaces on a single smooth rational cubic. The arithmetic construction uses a group-ring unit inducing an outer automorphism and a wreath product that excludes all unwanted orbits of small size.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Let $k$ be a number field. If smooth projective $k$-varieties are isomorphic over every completion of $k$, many of the usual ways of comparing them give identical answers. One can additionally require an isomorphism of Chow motives with integral coefficients over $k$. We ask how much freedom remains in the number of rational points. We impose the comparison even before quotienting algebraic cycles by rational equivalence.

The answer below permits an arbitrary finite list of finite counts. The same list holds over all extensions up to a given degree. Thus, for example, the varieties can have zero, one and two rational points respectively and acquire no new points over any quadratic or cubic field, while satisfying both comparisons. The bound on the extension degree is set before constructing the varieties.

\subsection{The number field theorem}
Use an algebraic closure of $k$ when speaking of geometric points. Write $\FEt(S)$ for the category of finite \'etale $S$-schemes, with all $S$-morphisms. For a rational point $o$ of $A$ and a map $T\to A$ put $T_o=T\times_A\Spec k$, using $o$. Our integral finite correspondences have coefficients in $\Z$, with either sign allowed. They form the category $\Cor_k$ recalled in Section~\ref{sec:cycles}. In particular an isomorphism there is witnessed by two cycles whose compositions equal the diagonal cycles.

\begin{theorem}\label{th:counts}
Fix a number field $k$, an integer $B\ge1$ and integers $c_1,\ldots,c_m\ge0$, with $m\ge1$. There are smooth projective geometrically integral varieties $X_1,\ldots,X_m$ of the same arbitrarily large dimension over $k$, a smooth projective geometrically integral variety $A$ with $o\in A(k)$, and morphisms $\pi_a:X_a\to A$ with the following properties.
\begin{enumerate}
\item For every finite extension $L/k$ of degree at most $B$,
\[
                  \# X_a(L)=c_a,\qquad \pi_a(X_a(L))\subseteq\{o\}.
\]
All these points are already defined over $k$.
\item Each $X_a$ has ample canonical bundle, index one and
\[
                       X_a(\A_k)^{\et,\Br}\ne\varnothing .
\]
The geometric fundamental groups are infinite.
\item Pullback induces an equivalence $\FEt(A)\simeq\FEt(X_a)$. For every $T\in\FEt(A)$ put $X_{a,T}=X_a\times_A T$. For $L$ as in part~{\rm(1)},
\[
                      \# X_{a,T}(L)=c_a\,\#T_o(L).
\]
\item At each place $v$ the $X_a$ are mutually isomorphic over $A_{k_v}$ after base change. The functors
\[
         \FEt(A)\longrightarrow\Cor_k,\qquad T\longmapsto X_{a,T},
\]
with maps given by graphs, are naturally isomorphic. The supports of the comparisons lie over equal points of $T$. In particular the integral Chow motives of the $X_{a,T}$ for fixed $T$ are isomorphic.
\end{enumerate}
The $X_a$ can be realized as the full schemes of one-dimensional enlargements of marked linear spaces of equal dimension on one smooth $k$-rational cubic hypersurface over $k$.
\end{theorem}

The index is the greatest common divisor of the degrees of closed points. In particular index one permits a zero-cycle of degree one with negative coefficients. When $c_a=0$ there is no effective zero-cycle of any positive degree at most $B$. The distinction between signed cycles and actual points occurs in several places in the proof.

We prove a stronger prescription. For each label $a$, let $D_a$ be any finite \'etale $k$-scheme with all residue degrees at most $B$, possibly empty. In place of the constant count one can require a closed embedding $D_a\hookrightarrow X_a$ inducing bijections
\begin{equation}\label{eq:finite}
                         D_a(L)\xrightarrow{\ \sim\ }X_a(L)
                       \qquad ([L:k]\le B)
\end{equation}
and mapping to $o$. For covers the right count becomes $\#D_a(L)\,\#T_o(L)$. The original theorem takes $D_a$ to consist of $c_a$ rational points. Formula~\eqref{eq:finite} also gives exact control of residue fields without choosing embeddings of them.

\begin{corollary}\label{cor:bir}
If the $c_a$ are distinct, the $X_a$ are pairwise nonbirational over every $L$ in the stated range. This also holds for the corresponding covers for any fixed geometrically connected $T\to A$ with $T_o(k)\ne\varnothing$. Such covers exist in unbounded degree.
\end{corollary}

\begin{proof}
A birational map of smooth projective varieties in characteristic zero identifies the pluricanonical rings. Indeed on a common smooth resolution the pullbacks of regular pluricanonical forms are regular. In the other direction a regular form upstairs is regular at all codimension-one points downstairs by the valuative criterion, and extends by normality. A projective variety with ample canonical bundle is recovered by taking the projective spectrum of this ring. An isomorphism would contradict the different counts. A finite \'etale cover has canonical bundle the pullback of that on the base, hence ample in this situation. The existence of the indicated connected covers is proved in Section~\ref{sec:covers}.
\end{proof}

\subsection{A separate theorem over a function field}
Write $F=k(s)$ for the function field of the parameter line $S=\PP^1_k$. We count a closed point once, regardless of the number of identifications of its residue field with a given extension. A marked linear space $M$ on a cubic $V$ has an enlargement scheme $E_j(V,M)$ parametrizing linear subspaces of $V$ containing $M$ and of projective dimension $\dim M+j$. It is the closed subscheme of a Grassmannian defined by restricting the cubic, with the functorial meaning detailed in Section~\ref{sec:cubic}.

\begin{theorem}\label{th:function}
Fix $k,B,m$ as in Theorem~\ref{th:counts} and $n\ge1$. For each $a=1,\ldots,m$ and $i=1,\ldots,n$ specify nonnegative multiplicities $c_{a,i}(E)$ of finite extensions $E/F$ of degree at most $B$, up to $F$-isomorphism, with finite support. There are a smooth $k$-rational cubic $V$ and $m$ marked linear spaces $M_a$ on $V$ such that the schemes
\[
        X_{a,j}=E_j(V,M_a)\longrightarrow S\qquad (1\le j\le n)
\]
carry flat surjective morphisms compatible with inclusion flags. Write $U_{a,j}$ for their generic fibres. The following assertions hold.
\begin{enumerate}
\item The total spaces and generic fibres are smooth, projective and geometrically integral with ample canonical bundle and arbitrarily large dimension. All fibres are geometrically connected.
\item The diagrams for different $a$ become isomorphic over $S_{k_v}$ at every place $v$ of $k$. For fixed $j$ the total spaces are mutually isomorphic in $\Cor_k$ and the generic fibres in $\Cor_F$, hence also in the respective categories of integral Chow motives.
\item Every closed point of $S$ lifts over its residue field. Each $U_{a,j}$ has index one and has a point over every completion of $F$ at a nontrivial absolute value and over every henselization at a nontrivial Krull valuation.
\item For each extension $L/F$ of degree at most $B$, the number of closed points of $U_{a,j}$ with residue field $F$-isomorphic to $L$ is
\begin{equation}\label{eq:profile}
\begin{cases}
 \aleph_0 &\text{if some } i>j \text{ and } E\hookrightarrow_F L
                       \text{ have } c_{a,i}(E)>0,\\
 c_{a,j}(L)&\text{otherwise}.
\end{cases}
\end{equation}
\end{enumerate}
\end{theorem}

At the top level, or with $n=1$, all lists are independent. At lower levels a larger linear space supplies a Grassmannian of smaller enlargements, which explains the infinite case in \eqref{eq:profile}. The function field statement concerns the generic fibre. Its closed specializations can have completely different arithmetic. In particular every closed parameter can lift even when the generic fibre has no closed point through degree $B$.

\subsection{Context and strategy}
Poonen constructed varieties without rational points for which even the \'etale Brauer--Manin obstruction is insufficient \cite{Poonen}. His argument makes essential use of a comparison of finite \'etale covers and Brauer groups with a base. Our projection to $A$ has similar comparison properties. It need not be a fibration over $A$. We use an ample complete intersection, or more generally a zero locus involving a Grassmannian, to prove both comparisons. The restriction on low-degree points comes from the gonality argument of Frey \cite{Frey} using Faltings' theorem \cite{Faltings}. This makes the construction existential.

Integral permutation equivalence can identify additive invariants in situations where the underlying objects differ. Examples include Scott's integral permutation representations \cite{Scott} and their arithmetic applications by Prasad \cite{Prasad}. See also Sutherland \cite{Sutherland} for distinctions between forms of arithmetic equivalence. We require elements of a group ring intertwining several homomorphisms, since we will twist the same geometric object and all its pullbacks. The input is a non-inner automorphism implemented by an integral unit, constructed by Hertweck \cite{Hertweck}. A central quotient of a wreath product converts this input into a precise small-orbit statement. In the matching action exactly one orbit has small size, and that orbit is a singleton. This removes any common multiplicity in the point counts.

Shafarevich's solvable realization theorem in its locally cyclic form \cite[Theorem 5.1]{KK} then gives twists that are locally isomorphic. We take signed sums of graphs and descend them as cycles to obtain the integral correspondences. The opposite roles of a group and its integral group ring are essential. On the finite sets used to prescribe points, the group actions can have different numbers of global fixed points even though their linearizations admit the required intertwiners.

We give the construction first over the ground field and over a parameter line in parallel. A separate argument with reduced norms supplies the extra local conditions over $k(s)$. The final cubic construction realizes the actual parameter schemes, including their scheme structures on nonreduced tests. The incidence calculation of arithmetic points only needs reduced sets on certain prescribed slices. We will distinguish these two uses of equations.

\section{An action with one small orbit or none}\label{sec:groups}

This section produces the finite data used throughout the paper. For a finite set with a group action, an orbit is called small in this section if its size is at most the fixed positive integer $B$.

\begin{proposition}\label{prop:group}
There exist a finite solvable group $J$, a finite group $G$, embeddings $\rho_a:J\hookrightarrow G$ for $1\le a\le m$, and units $u_a\in\Z[G]^\times$ of augmentation one such that
\begin{equation}\label{eq:intertwine}
                 u_a\rho_1(h)u_a^{-1}=\rho_a(h)
                              \qquad(h\in J).
\end{equation}
For $T_a=G/\rho_a(J)$ with $J$ acting on the left through $\rho_b$, the small orbits are as follows.
\begin{enumerate}
\item When $a=b$ there is exactly one small orbit, the fixed point of the identity coset.
\item When $a\ne b$ there is no small orbit.
\end{enumerate}
For every cyclic subgroup $C$ of $J$ the homomorphisms $\rho_a|_C$ are mutually conjugate in $G$.
\end{proposition}

It is important that the estimate in the second assertion applies to stabilizers of index up to $B$, not just to fixed points for $J$. Similarly the first assertion requires control of all other orbits in the matching action. We prove both by enlarging a single group and removing a central subgroup.

\subsection{An integral normalizing unit}
We use Hertweck's counterexample to the normalizer problem \cite{Hertweck}. The ingredient we need is a finite solvable group $H$ with an outer automorphism $\alpha$ and a unit $w\in\Z[H]^\times$ satisfying
\[
                          \alpha(x)=wxw^{-1}\qquad(x\in H).
\]
Here $H$ is the subgroup with the non-inner automorphism in that construction. Solvability follows also from the two-prime order of the ambient example by Burnside's theorem. The augmentation $\Z[H]\to\Z$ sends a unit to a sign, and replacing $w$ by $-w$ if necessary gives augmentation one. In particular $H$ is nontrivial. The automorphism fixes $Z(H)$ pointwise, since those group elements are central in the group ring.

Choose a prime $r>B|H|+2$. Let
\[
            P=H^r\rtimes\langle\tau\rangle,\qquad
            |\tau|=r,\qquad D=\{(z,\ldots,z)\mid z\in Z(H)\},
\]
where $\tau$ shifts the factors cyclically and indices are read modulo $r$. Then $D=Z(P)$. Indeed no element with nonzero shift centralizes the elements supported on one coordinate. A base tuple in the centre centralizes each copy of $H$ and is invariant under the shift.

Set $J=P/D$. The group is solvable by stability under direct products, extensions and quotients. Apply $\alpha$ in each coordinate of $H^r$ and fix $\tau$. This defines an automorphism $\beta$ of $P$, implemented by $w^{\otimes r}$ under
\[
                   \Z[H]^{\otimes r}\simeq\Z[H^r]\subset\Z[P].
\]
Indeed that tensor unit is invariant under the shift and hence commutes with $\tau$. The image $v$ of the tensor in $\Z[J]$ is a unit, with inverse the image of the inverse tensor. It induces an automorphism $\gamma$ of $J$ by conjugation. We need two quantitative properties of this quotient.

\begin{lemma}\label{lem:classes}
Each nonidentity conjugacy class of $J$ has size greater than $B$.
\end{lemma}

\begin{proof}
Consider first a noncentral element of $P$ in $H^r$. A nonconstant tuple has $r$ cyclic translates, since the shift has prime order. A constant tuple $(x,\ldots,x)$ outside $D$ has at least $2^r$ conjugates under $H^r$, since $x$ is noncentral and the conjugations can be chosen independently.

For an element $a\tau^e$ with $e\not\equiv0\bmod r$, an element $x$ in its centralizer in the base satisfies
\[
                       x_i=a_i x_{i-e}a_i^{-1}.
\]
One coordinate determines the entire tuple, since $e$ generates $\Z/r$. Hence the orbit under the base has size at least $|H|^{r-1}$. In all cases the full conjugacy class has at least $r$ elements. Its image in $J$ is the entire conjugacy class of the image, and fibres have size at most $|D|$. The result follows from $r>B|D|$.
\end{proof}

In particular $J$ is centreless. The quotient by $D$ has removed the extra fixed points that central tuples would otherwise yield.

\begin{lemma}\label{lem:outer}
There is no subgroup $U_0\subseteq J$ with $[J:U_0]\le B$ and no element $g_0\in J$ for which
\[
                   \gamma(x)=g_0xg_0^{-1}\qquad(x\in U_0).
\]
\end{lemma}

\begin{proof}
Suppose such a pair exists. Lift $U_0$ to its full inverse image $U$ in $P$ and choose a lift $g$ of $g_0$. On $U$ the function
\[
                        d(x)=\beta(x)(gxg^{-1})^{-1}
\]
has values in $D$. It is a homomorphism, as follows by writing $\beta(x)=d(x)gxg^{-1}$ and using centrality of $D$ in multiplying two such expressions. Thus
\[
               V=\ker(d)\cap H^r,\qquad [H^r:V]\le B|D|<r.
\]
On $V$ the identity $\beta(x)=gxg^{-1}$ holds in $P$.

If $g$ lies in the base then the projection of $V$ to each coordinate of $H^r$ is a proper subgroup of $H$. A surjective projection would identify $\alpha$ on all of $H$ with conjugation by that coordinate of $g$. Containment in the product of the projections gives $[H^r:V]\ge2^r$. If instead $g=a\tau^e$ with nonzero shift, the equations are
\[
                        \alpha(x_i)=a_i x_{i-e} a_i^{-1}.
\]
The invertibility of $\alpha$ once again makes the tuple determined by a single coordinate, and $[H^r:V]\ge |H|^{r-1}$. Both estimates contradict the strict upper bound $r$.
\end{proof}

\subsection{The graph embeddings}
Choose $q\ge1$ with $2^q\ge m$ and distinct words $\lambda(a)\in\{0,1\}^q$. Put $G=J^{q+1}$ and for a word $\lambda$ set
\[
       \rho_\lambda(h)=
            (h,\gamma^{\lambda_1}(h),\ldots,\gamma^{\lambda_q}(h)).
\]
Take $\rho_a=\rho_{\lambda(a)}$. The integral group ring of a direct product is the tensor product of the integral group rings, so
\[
       u_a=1\otimes v^{\lambda(a)_1-\lambda(1)_1}
                   \otimes\cdots\otimes v^{\lambda(a)_q-\lambda(1)_q}
\]
has the required augmentation and satisfies \eqref{eq:intertwine}. The comparison from $a$ to $b$ uses $u_bu_a^{-1}$.

\begin{proof}[Proof of Proposition~\ref{prop:group}]
For $\lambda=\lambda(a)$, each coset modulo $\rho_\lambda(J)$ has a unique representative $(1,x_1,\ldots,x_q)$. This is obtained by multiplying on the right by the graph element with prescribed first coordinate. The action of $h\in J$ via $\rho_\mu$, for $\mu=\lambda(b)$, now replaces each $x_i$ by
\begin{equation}\label{eq:coset}
                    \gamma^{\mu_i}(h)x_i\gamma^{\lambda_i}(h)^{-1}.
\end{equation}
When $\mu=\lambda$ the projection of an orbit on the $i$th coordinate is the entire conjugacy class of $x_i$. Lemma~\ref{lem:classes} forces all coordinates of a small orbit to be the identity, giving exactly the stated fixed point. When $\mu\ne\lambda$ choose a differing coordinate. In the stabilizer of a tuple, \eqref{eq:coset} identifies $\gamma$ with conjugation by $x_i$ or $x_i^{-1}$ according to that coordinate. The stabilizer has index greater than $B$ by Lemma~\ref{lem:outer}.

Finally apply any complex representation of $G$ to the conjugating group-ring unit. It gives an invertible linear map, so $\rho_a(h)$ and $\rho_b(h)$ have the same character values in all irreducible representations. By the character separation theorem for finite groups \cite{SerreRep} they are conjugate in $G$. On a cyclic subgroup choose a conjugator for a generator, which then works for all its powers.
\end{proof}

\subsection{Realization over the ground field}
Fix a Galois extension $K/k$ with group identified with $J$ and with cyclic decomposition groups at every place. This is the locally cyclic realization theorem for finite solvable groups over a number field, as stated in \cite[Theorem 5.1]{KK}. The ramified primes can be taken to have decomposition group equal to their cyclic inertia group. At unramified finite primes the group is generated by Frobenius, and the archimedean groups have order at most two.

For a $k$-scheme $Y$ with $k$-defined $G$-action, let $Y^{(b)}$ denote the form obtained by giving $Y_K$ the semilinear descent action
\begin{equation}\label{eq:twist}
                              h\longmapsto \rho_b(h)h .
\end{equation}
All twists below are effective. They are finite schemes, schemes in projective spaces with descent from honest linear representations, or pullbacks of such schemes. Ordinary Galois descent for vector spaces gives split projective spaces in the linear case. We also use $K(s)/k(s)$, with the same group and no change in the finite constant sets.

\begin{corollary}\label{cor:orbits}
Regard $T_a$ as a constant finite scheme with its left $G$-action. If $L$ has degree at most $B$ over $k$, then
\[
         T_a^{(b)}(L)=
         \begin{cases}
          \{\ast\}&a=b,\\
          \varnothing&a\ne b.
         \end{cases}
\]
The singleton is defined over $k$. This also holds with $k,K$ replaced by $k(s),K(s)$. At each completion of $k$ the forms $Y^{(b)}$ in \eqref{eq:twist} are isomorphic, by maps compatible with every $G$-equivariant morphism between the original schemes.
\end{corollary}

\begin{proof}
In a finite \'etale scheme split by $K$ the degrees of the closed points are the sizes of the $J$-orbits on geometric points. An $L$-point factors through a closed point of degree at most $[L:k]$. Proposition~\ref{prop:group} gives the assertion, including uniqueness. The same proof applies over $k(s)$ since $K\otimes_k k(s)=K(s)$ is a field. For the local assertion choose a place of $K$ over the given place. The descent action there uses a cyclic subgroup. A conjugating element of $G$ for the restricted homomorphisms intertwines the two descent actions and works on every $G$-scheme under consideration.
\end{proof}

In applying this corollary to a product of $T_a$ with an additional finite scheme, the degree of the field of the additional point need not be prime to $[K:k]$. Projection to the twisted $T_a$ already enforces the asserted uniqueness, irrespective of any intersections of fields.

\section{Descent of integral graph correspondences}\label{sec:cycles}

Let $k$ have characteristic zero, and retain a finite Galois extension $K/k$ with group $J$. The arguments of this section also apply when $k$ is replaced by the function field in Theorem~\ref{th:function}. We use the additive category $\Cor_k$ of smooth separated schemes of finite type with integral finite correspondences as in Mazza, Voevodsky and Weibel \cite[Lecture 1]{MVW}. For smooth $Y,Y'$ a generator of $\Cor_k(Y,Y')$ is an integral closed subscheme of $Y\times Y'$ finite and surjective over a component of $Y$. General morphisms are integral linear combinations. The graph of a morphism is interpreted as the sum of its components. Composition uses intersection on a triple product and projection of the resulting cycle along the middle factor.

\subsection{Cycle descent before taking quotients}
The following elementary descent fact avoids any assertion that integral Chow groups inject under scalar extension.

\begin{lemma}\label{lem:cycles}
For a finite type $k$-scheme $W$, flat pullback along $W_K\to W$ identifies the group of cycles of dimension $d$ on $W$ with the $J$-invariant cycles of that dimension on $W_K$.
\end{lemma}

\begin{proof}
An integral closed subscheme $Z$ of $W$ becomes reduced after this separable extension. At its generic point the algebra $k(Z)\otimes_k K$ is finite \'etale over $k(Z)$ and the group acts transitively on its field factors. Otherwise a nontrivial union of orbits gives an invariant idempotent in the algebra, contradicting $(k(Z)\otimes_k K)^J=k(Z)$. Thus $[Z]$ pulls back to the sum of one orbit of primes with multiplicities one.

Conversely take the reduced closed image of a prime on $W_K$. It is integral of the same dimension by finiteness. The generic point of the chosen prime is one of the factors just described, so the orbit sum is exactly the pullback of the reduced image. Distinct images have disjoint sets of primes over their generic points. The result follows by freeness of the cycle group.
\end{proof}

\begin{proposition}\label{prop:cycles}
Let $Y$ be smooth and projective over $k$ with an action of $G$. Use \eqref{eq:twist} to form $Y^{(a)}$ and $Y^{(b)}$. Suppose $u\in\Z[G]^\times$ satisfies
\[
                        u\rho_a(h)=\rho_b(h)u
                              \quad\text{for all }h\in J .
\]
Then there is an isomorphism
\[
                         Z_u:Y^{(a)}\longrightarrow Y^{(b)}
                                      \quad\text{in }\Cor_k.
\]
Its supports are finite over both sides. For a $G$-invariant morphism $Y\to S_0$ to a separated scheme with trivial action, they lie in the fibre product over $S_0$. The construction is natural for equivariant morphisms and respects multiplication of consecutive intertwiners. For $Y$ pure of dimension $d$ it induces an isomorphism of integral Chow motives.
\end{proposition}

\begin{proof}
Identify both forms over $K$ with $Y_K$ and write $u=\sum_{g\in G}n_g g$. Consider the cycle
\begin{equation}\label{eq:graphs}
                  \sum_{g\in G} n_g[\Gamma_g]
                \quad\text{on}\quad (Y^{(a)}\times Y^{(b)})_K .
\end{equation}
Here $\Gamma_g$ is the graph of the action of $g$ on $Y_K$. With the descent actions on the two factors, $h$ takes this graph to the graph of $\rho_b(h)g\rho_a(h)^{-1}$. The intertwining hypothesis gives invariance of the whole sum, even when distinct group elements have the same graph on some components. Lemma~\ref{lem:cycles} yields a unique cycle $Z_u$ over $k$.

For an integral component of its support, after scalar extension each prime above it is a graph on a component. Its projections are proper, by projectivity, and quasi-finite because every geometric fibre is contained in a finite union of graph fibres. Proper quasi-finite morphisms are finite. Its image in the source is a component, since the image is irreducible and closed and becomes a union of components on extension to $K$. Smoothness implies that the components of the source are disjoint. The same argument works on the target side. If all graphs preserve a morphism to $S_0$, their supports lie over the diagonal there. This containment descends, and gives the asserted support condition for the separated bases used here.

To check composition, take a further twist and an intertwiner $u'$ from the second twist to the third. Over $K$, two successive graphs meet in the triple product along
\[
                          y=g(x),\qquad z=g'(y).
\]
The equations have independent normal directions since the first is a graph with free source and the second introduces the new coordinate $z$. In local smooth coordinates this gives a regular intersection of multiplicity one, projecting isomorphically to the graph of $g'g$. The calculation holds on each component. Composition of these cycles commutes with separable extension of the base field. Indeed étale pullback preserves the local intersection multiplicities here and flat base change commutes with the proper pushforward on the supports \cite{Fulton}. Equivalently one can check the intersections componentwise after splitting the primes, using that a finite étale local extension at a generic point does not change the length of a finite length module. Therefore
\[
                             Z_{u'}\circ Z_u=Z_{u'u}
\]
by injectivity on cycles. Applying this formula to $u^{-1}$ in both orders gives the two diagonal cycles.

For a $G$-equivariant map $f:Y\to Y'$ the graph compositions after scalar extension are graphs of $f\circ g$ and $g\circ f$. They agree term by term. The graph composition formula and descent prove naturality. Finally when $Y$ is projective of pure dimension $d$, these cycles have dimension $d$ on the products, and the same compositions are used for covariant Chow motives with integral coefficients. Passing to rational equivalence gives inverse morphisms there.
\end{proof}

\begin{remark}
The proof uses invariance of a specific cycle, with inverse identities holding as cycles. Descending a class modulo rational equivalence by summing over the Galois group would in general introduce a factor of $[K:k]$. That factor could not be discarded in the integral assertion. Also, the isomorphisms obtained here need not be effective correspondences in the sense of nonnegative coefficients. The graph sum for a unit of augmentation one can have both signs.
\end{remark}

\subsection{Pullbacks and diagrams}
Suppose $Y\to A$ is invariant and $T\to A$ is finite \'etale. Equip $Y\times_A T$ with the original action on $Y$ and trivial action on $T$. It is smooth and projective over $k$ if $Y$ is, and
\[
               (Y\times_A T)^{(a)}=Y^{(a)}\times_A T .
\]
Every morphism of covers of $A$ gives an equivariant map before twisting. The units $u_bu_a^{-1}$ in Proposition~\ref{prop:group} work simultaneously for these maps, by Proposition~\ref{prop:cycles}. They satisfy the cocycle identity for three labels. Thus this construction gives actual natural isomorphisms of functors with values in $\Cor_k$. A simultaneous choice of local conjugators gives analogous natural isomorphisms of ordinary schemes locally.

If a second base $S$ is fixed by the action, the same argument works for the generic fibre over $S$ provided it is smooth projective and the splitting extension remains a field. For the parameter line both conditions will hold. It also works by restriction to each common smooth fibre at a rational parameter. Descent for those fibres can be carried out directly using their own graph sums. We do not need any injectivity or specialization assertion for Chow groups of singular fibres.

\section{A finite set of possible images and a local auxiliary scheme}
\label{sec:arithmetic}

We construct two different auxiliary objects. One restricts the images of points over all the fields under consideration to a finite set. The other supplies local points and index one without adding any of the low-degree points to be counted.

\subsection{A curve of large gonality}
For a smooth projective geometrically integral curve, its geometric gonality is the least degree of a nonconstant morphism to the projective line over an algebraic closure. Take a smooth plane curve $C/k$ of degree $d>2B+1$ with a rational point $o_C$, for example
\[
                   X^d+Y^d=Z^d,\qquad o_C=[1:0:1].
\]
Its geometric gonality is greater than $2B$. Here is a direct verification of the inequality. Any $e\le d-2$ distinct geometric points impose independent conditions on plane forms of degree $d-3$. To separate one from the others, take a product of $e-1$ lines, each through one of the other points and avoiding the chosen point, and multiply by a power of a line avoiding the chosen point. By adjunction these forms induce canonical sections. Thus for the divisor $D$ of the $e$ points one has $h^0(K_C-D)=g(C)-e$, so Riemann--Roch gives $h^0(D)=1$. A map of degree $e$ would in characteristic zero have a general fibre with $e$ distinct points in a moving linear system, a contradiction.

\begin{lemma}\label{lem:frey}
There is a finite reduced closed subscheme $T_C\subset C$ containing $o_C$ through which every point over each of the following fields factors:
\begin{enumerate}
\item a finite extension of $k$ of degree at most $B$,
\item a finite extension of $k(s)$ of degree at most $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $1\le e\le B$ consider the Abel map
\[
 b_e:\Sym^e C\longrightarrow \Pic^0(C),\qquad
                   D\longmapsto [D-eo_C].
\]
It has at most one geometric point in a fibre. Two distinct effective linearly equivalent divisors of degree $e$ would, on removing their common part, give a nonconstant rational function of degree at most $e$. The image $W_e$ of $b_e$ is closed by projectivity.

We recall the finiteness argument of Frey \cite{Frey}. If $W_e(k)$ were infinite, the Mordell--Weil theorem and Faltings' theorem on subvarieties of abelian varieties \cite{Faltings} would imply that $W_e$ contains a translate $z+P$ of a positive-dimensional abelian subvariety over $\ol k$. For each $p\in P(\ol k)$ take the effective divisors corresponding to $z+p$ and $z-p$. Their sum is in a fixed linear system of degree $2e$. These sums cannot all be the same divisor, since a fixed effective divisor has only finitely many decompositions into two effective divisors. A moving linear system of this degree contradicts the gonality bound $2e\le2B$. This proves finiteness.

Each closed point of $C$ of degree $e$ gives an effective divisor defined over $k$ by its orbit of geometric points. Thus there are only finitely many such closed points. Let $T_C$ be the reduced union over the indicated degrees. It contains $o_C$.

For the second assertion let $L/k(s)$ have degree $e\le B$ and let $x\in C(L)$. The sum of the $e$ conjugate points, allowing repetitions, defines a $k(s)$-point of $\Sym^e C$. This is a rational map from $\PP^1_k$ and it extends to a morphism by properness. Its composite with $b_e$ is constant, since an abelian variety in characteristic zero contains no rational curves. For example, the invariant differentials span its cotangent spaces and pull back to zero on $\PP^1$. The image of the original morphism is then a single point by the geometric fibre assertion, and evaluating at a $k$-point of the line shows it is defined over $k$. Its divisor is supported on $T_C$. In particular $x$ factors through $(T_C)_L$.
\end{proof}

For each positive integer $R$ put
\begin{equation}\label{eq:A}
             A=C^R,\quad o=(o_C,\ldots,o_C),\quad \Sigma=T_C^R .
\end{equation}
Here $\Sigma$ is finite \'etale by characteristic zero. The two bounded-degree assertions hold coordinate by coordinate on $A$ with $\Sigma$ in place of $T_C$. We are free to increase $R$ after making the choices of finite equations that will prescribe the different fibres. The number of points of $\Sigma$ may increase. It does not enter our dimension inequalities because it affects the positivity needed for interpolation, rather than the number of equations.

\subsection{Local points in two coprime degrees}
We will also need the following finite scheme. Choosing it first over $\Q$ makes its local property convenient for both arbitrary number fields and valuations of $k(s)$.

\begin{lemma}\label{lem:local}
There is a finite \'etale $k$-scheme $Z$ which has points over every $k_v$ and has index one. It has no point over a field of degree at most $B$ over $k$ or over $k(s)$. Moreover it can be obtained from $\Q$ by base change from a scheme with points over every completion of $\Q$.
\end{lemma}

\begin{proof}
Choose distinct odd primes $p,p'>B[k:\Q]$ and three distinct rational primes $r_1,r_2,r_3$. Over $\Q$ take the disjoint union of the root schemes of
\begin{equation}\label{eq:local}
        X^p-\prod_{\nu=1}^3 r_\nu^{a_\nu}
           \quad(0\le a_\nu<p,\ \text{not all zero}),\qquad
        X^{p'}-r_1.
\end{equation}
Each polynomial is irreducible. For instance a root of the first has valuation $a_\nu/p$ at any extension of the $r_\nu$-adic valuation with $a_\nu\ne0$, normalized so that $r_\nu$ has valuation one. Its ramification index is divisible by $p$, forcing the full degree. The same proof works for $p'$. Separability is automatic.

At every place $v$ of $\Q$,
\[
                  \dim_{\F_p}\Q_v^\times/\Q_v^{\times p}\le2.
\]
For the real place use oddness. At a finite place the valuation contributes one dimension. Away from $p$, principal units have bijective $p$th power map by Hensel's lemma and the residue units are cyclic. At $p$ the logarithm identifies the principal units with $p\Z_p$ and the residue units have order prime to $p$ \cite{SerreLocal}. Thus the three classes of $r_\nu$ are linearly dependent. A nonzero dependence gives a root of one of the first polynomials in \eqref{eq:local}. In particular over every completion there is a simple root, since the polynomial is separable and the field has characteristic zero.

Let $Z$ be the base change to $k$. Each of the components of degrees $p,p'$ over $\Q$ gives a finite \'etale scheme of that same total degree over $k$, hence a zero-cycle of that degree. These coprime degrees give index one. A field of degree at most $B$ over $k$ has degree at most $B[k:\Q]$ over $\Q$ and cannot contain a root. For $k(s)$ use the same argument over $\Q(s)$, where the displayed polynomials remain irreducible by pure transcendence. This proves all assertions.
\end{proof}

The points supplied by this lemma will lie over $o$ on the constructed varieties. This common rational image is useful for the Brauer--Manin pairing. A collection of unrelated local points of an arbitrary index-one variety would not suffice for that argument.

\section{A projective family over the parameter line}\label{sec:norms}

For the function field assertion we must provide a point over the residue field of every closed parameter without adding a generic point of degree at most $B$. Using only a finite scheme over $k$ would fail at a rational parameter. We use the reduced norm of a division algebra of prime degree. The prime degree allows direct control of the boundary of a projective equation. The auxiliary family itself will not be required to be smooth or to have an ample canonical bundle.

\begin{proposition}\label{prop:norm}
There is a projective $k$-scheme $W$ with a morphism $W\to S=\PP^1_k$ such that
\begin{enumerate}
\item each point of $S$ over a number field extending $k$ lifts to a point over the same field at which $W\to S$ is smooth,
\item the generic fibre of $W$ has no point over any extension of $F=k(s)$ of degree at most $B$.
\end{enumerate}
\end{proposition}

\subsection{Choice of the algebra}
Fix a prime $l>B$ and two distinct finite places of $k$. By the Albert--Brauer--Hasse--Noether theorem and the period-index equality for number fields, there is a central division algebra $\Delta$ of degree $l$ with invariants $1/l,-1/l$ at the two places and zero elsewhere \cite{Reiner,GS}. The degree is the square root of the dimension. In particular the algebra splits at every real place. For every number field $k'$ over $k$, the Hasse--Schilling--Maass norm theorem gives
\begin{equation}\label{eq:HS}
                    \Nrd_{\Delta_{k'}}(\Delta_{k'}^\times)=k'^\times .
\end{equation}
Indeed only real places of ramification could impose sign restrictions \cite[Section 33]{Reiner}. There are none, since real embeddings restrict to real embeddings of $k$.

Write the reduced norm as a homogeneous form of degree $l$ in the $l^2$ coordinates of $x\in\Delta$. Over $S$ with coordinates $[s_0:s_1]$ and $s=s_1/s_0$ consider the projective equation
\begin{equation}\label{eq:norm}
                s_0\Nrd_\Delta(x)=s_1 z^l,\qquad
                [x:z]\in\PP(\Delta\oplus k).
\end{equation}
Denote its reduced zero scheme by $W_0$. Over $s\ne0,\infty$ the open $z=1$ is the reduced norm map on the invertible elements. After splitting $\Delta$ this is the determinant map $\GL_l\to\Gm$, smooth since the differential of the determinant at an invertible matrix is nonzero. Thus \eqref{eq:HS} gives the desired lifts at all those parameters. The parameters $0,\infty$ will be covered by a second copy.

\subsection{The valuation of a reduced norm}
We show that \emph{every} point of the generic fibre of \eqref{eq:norm} over a finite extension $L/F$ has $l\mid [L:F]$. This includes points with $z=0$.

First $\Delta_F$ is division, since it embeds in the Laurent series division ring $\Delta((s))$ over $k((s))$. This latter identification follows by choosing a $k$-basis of $\Delta$ and extending scalars. Each nonzero Laurent series has invertible leading term and a formal inverse constructed by a geometric series after factoring off that term. A finite dimensional algebra over a field with no zero divisors is division by injectivity of multiplication.

Let $d=[L:F]$ and suppose $l\nmid d$. A central simple algebra of degree $l$ over $L$ is either division or split, by the matrix description over its division representative and primality of $l$. If $\Delta_L$ split, its natural simple module $L^l$ would be a left vector space over $\Delta_F$ by restriction. Its dimension $ld$ over $F$ would be divisible by $l^2=\dim_F\Delta_F$, a contradiction. Hence $\Delta_L$ is division. A point on the boundary $z=0$ would have nonzero $x$ of reduced norm zero in this division algebra, which is impossible.

A point off the boundary gives an invertible $y\in\Delta_L$ with $\Nrd_{\Delta_L}(y)=s$. Consider left multiplication by $y$ on $\Delta_F\otimes_F L$, a free right $\Delta_F$-module of rank $d$. Its matrix $M_y$ is invertible and
\begin{equation}\label{eq:transfernorm}
                        \Nrd_{M_d(\Delta_F)}(M_y)=s^d .
\end{equation}
To verify this, extend scalars to an algebraic closure of $F$. The separable algebra $L$ splits into its $d$ embeddings, so after a change of basis the matrix in $d$ by $d$ blocks is block diagonal. The determinant in degree $dl$ is the product of the $d$ conjugate determinants of the split matrices for $y$. Each equals $s$.

For any $a\ne0$ in $\Delta((s))$ write $a=s^h(a_0+a_1s+\cdots)$ with $a_0\ne0$. The polynomial law for the norm gives
\[
                \Nrd(a)=s^{lh}\left(\Nrd_\Delta(a_0)+O(s)\right).
\]
The constant inside parentheses is nonzero. Thus the valuation is divisible by $l$. The same divisibility holds for the reduced norm of any invertible matrix over $\Delta((s))$. Indeed Gaussian elimination over a division ring reduces such matrices by row additions, row exchanges and multiplication of a row by a nonzero element. After splitting, the first have determinant one, the second determinant $(-1)^l$, and the third the reduced norm of the multiplier. Applying this to \eqref{eq:transfernorm} in $k((s))$ forces $l\mid d$, the desired contradiction.

\begin{proof}[Proof of Proposition~\ref{prop:norm}]
Let $\psi:S\to S$ be given by $\psi(s)=(s-1)/(s+1)$ and set
\[
                                W=W_0\sqcup\psi^*W_0 .
\]
For each parameter at least one of $s,\psi(s)$ is finite and nonzero. The smooth open and \eqref{eq:HS} yield a lift on that component. The degree divisibility argument holds on the second component as well by using $\psi(s)$ as rational coordinate. A field-valued point belongs to a single component of the disjoint union. This proves both assertions.
\end{proof}

\subsection{Henselian lifts}
We record how the two auxiliary schemes cover the places of $F$. This will be applied to any $F$-variety receiving morphisms from $W_F$ and $Z_F$, where $W_F$ here and below denotes the fibre of $W$ over the generic point of $S$.

\begin{lemma}\label{lem:places}
Such a variety has index one and a point over every completion and henselization described in Theorem~\ref{th:function}.
\end{lemma}

\begin{proof}
The zero-cycles of coprime degrees on $Z$ give zero-cycles of the same degrees after extension and pushforward. In this use of pushforward, a point over an extension of degree $d$ gives a zero-cycle of degree $d$ even if its image point has smaller residue degree.

Consider a nontrivial Krull valuation of $F$ trivial on $k$. By properness it has a centre on $S$ and the centre must be a closed point, since the valuation is nontrivial. Its ring dominates the discrete valuation ring of this point and has the same fraction field. Writing each nonzero function as a power of a uniformizer times a unit shows the two valuation rings coincide. The smooth lift from Proposition~\ref{prop:norm} gives a point over the henselization by the smooth lifting property \cite{BLR}. It also lifts over the completion. Only smoothness of the auxiliary map at that point is used.

If a Krull valuation is nontrivial on $k$, its restriction to $\Q$ is nontrivial since $k/\Q$ is algebraic. It is a positive multiple, in its ordered value group, of a prime-adic valuation on $\Q$. This follows also from the prime ideal of positive-value integers and the fact that every integer has nonnegative value. Choose a polynomial $f$ from \eqref{eq:local} with a root at that prime in the completion of $\Q$. The root is integral and simple. Approximate it by an integer $a$ so closely that
\[
                              v(f(a))>2v(f'(a)).
\]
This inequality between values of rational constants persists for the given valuation, even if it has higher rank. Hensel's lemma in the henselization then gives a root. For instance applying the simple-root form to $f(a+f'(a)X)/f'(a)^2$ at zero proves the assertion. Thus $Z$ supplies the required point.

Finally a nontrivial absolute value trivial on $k$ is nonarchimedean, and the closed-point argument applies. If its restriction to $k$ is nontrivial, the completion contains the completion of $\Q$ at the underlying place, including the real place in the archimedean case. Use the local points of $Z$ from Lemma~\ref{lem:local}.
\end{proof}

\section{An equivariant incidence construction}\label{sec:incidence}

We now build the smooth varieties on which to perform the twists. To treat both theorems at once let $S$ be either $\Spec k$ or $\PP^1_k$, with dimension $\delta=0$ or $1$. In the first case we shall use $n=1$. Put $F_S=k(S)$. The distinction between $S$ and $A$ matters. The spaces constructed below dominate $S$, whereas all their points of bounded degree over $F_S$ are forced into a single slice of $A$.

\subsection{Input schemes and invariant equations}
Let $Y_1,\ldots,Y_n$ be projective $S$-schemes with $G$-actions over $S$, allowing empty schemes. Assume $Y_n$ includes $S\times Z$ as a disjoint summand fixed pointwise by $G$. We use only reduced input schemes. Embed their disjoint union equivariantly over $S$ in
\[
                                S\times\PP^N
\]
with $G$ acting through a linear representation on the coordinate space and trivially on $S$. This is possible as follows. For each $Y_i$ take an embedding into a projective space over $k$. Take the product of its translates, indexed by the elements of $G$, and then the Segre map. The product is a closed embedding because one of the maps is already a closed embedding and the other targets are separated. Permuting the factors gives a linear action on the tensor product. Place the resulting embeddings in disjoint projective coordinate subspaces and include the graph of the map to $S$. We allow extra coordinates to ensure $N\ge1$.

For $1\le j\le n$ write
\[
                        Y_{\ge j}=\coprod_{i\ge j}Y_i
                          \subseteq S\times\PP^N .
\]
We use bidegree $(e,d)$ on this product, omitting the first degree for a point base.

\begin{lemma}\label{lem:invariant}
There is a common bidegree $(e,d)$, with $d\ge1$ and $e\ge3$ in the line case, having both of the following properties.
\begin{enumerate}
\item Each $Y_{\ge j}$ is the common zero set on geometric points of a finite list of $G$-invariant forms of that bidegree defined over $k$.
\item The invariant forms of this bidegree generate the corresponding line bundle everywhere.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a sufficiently positive bidegree $(e_0,d_0)$ so the ideal sheaves of the finitely many $Y_{\ge j}$ twisted by this line bundle are globally generated, using Serre's theorem \cite{Hartshorne}. For a geometric point outside $Y_{\ge j}$, its full orbit is outside. For each point of the orbit the forms vanishing there give a proper linear subspace of the space of sections vanishing on $Y_{\ge j}$, after extension of scalars. We can choose a $k$-rational section $f$ outside this finite union, since $k$ is infinite and $k$-rational coefficient tuples are Zariski dense even after scalar extension. The product $\prod_{g\in G}g f$ is invariant, vanishes on the prescribed union and does not vanish at the chosen point. Take a basis for the span of all such products in bidegree $|G|(e_0,d_0)$. The same argument with the empty closed set proves global generation by invariants. The initial bidegree can be increased as necessary.
\end{proof}

The invariant equations in this lemma may thicken the prescribed schemes. It is their geometric zero sets that we use. Every form used for a prescribed closed union vanishes on that union as a section, so the inclusion of the reduced scheme still defines a morphism into the zero scheme.

\subsection{The matrix on the finite slices}
Arrange the lists of Lemma~\ref{lem:invariant} as the columns of an $r$ by $n$ matrix $D_0$ on $S\times\PP^N$. Use disjoint sets of rows for the different columns, with other entries zero. Similarly form $D_1$ using a generating list of invariant sections in each column, again in disjoint rows. Enlarge $r$ by padding with zeros until both matrices have the same size and
\begin{equation}\label{eq:rows}
                              r>\max(n,N+1).
\end{equation}
These are numerical choices independent of the number $R$ of curve factors in \eqref{eq:A}. At a geometric point belonging to $Y_i$, the kernel of $D_0$ in the column space $k^n$ after extending scalars is
\begin{equation}\label{eq:kernel}
                      W_i=\langle e_1,\ldots,e_i\rangle.
\end{equation}
Indeed the first $i$ columns vanish there and the rest are nonzero with disjoint supports. Outside the union the kernel is zero. The matrix $D_1$ has full column rank at every geometric point.

Choose $R$ as large as desired subject to
\begin{equation}\label{eq:R}
                           R-rn>N+n^2+6.
\end{equation}
Use $A$, $o$ and $\Sigma$ of \eqref{eq:A} for this $R$. Put
\[
             P=S\times A\times\PP^N,\qquad
             M=\OO_S(e)\boxtimes L_A\boxtimes\OO_{\PP^N}(d)
\]
with the first factor trivial when $\delta=0$. Take $L_A$ a sufficiently high power of a very ample line bundle. We require that sections of $L_A$ prescribe arbitrary first jets along the finite reduced subscheme $\Sigma$, and that $\mathcal I_\Sigma L_A$ be generated by its sections. The exact sequence for $\mathcal I_\Sigma^2$ and Serre vanishing give the first requirement, and global generation for high twists gives the second.

A line bundle on the finite \'etale scheme $\Sigma$ is trivial. Fix a trivialization there and prescribe a matrix $D$ of sections of $M$ by
\begin{equation}\label{eq:slices}
                D|_o=D_0,\qquad D|_{\Sigma-\{o\}}=D_1,
\end{equation}
where the restriction refers to the $A$ coordinate. Require every entry to be invariant, with $G$ acting trivially on the row and column spaces. These conditions define a nonempty affine space $\mathcal P$ over $k$. Interpolating the values on $\Sigma$ with sections of $L_A$ gives one matrix, and we may vary each entry independently by products of invariant forms on $S\times\PP^N$ and sections of $\mathcal I_\Sigma L_A$.

For $1\le j\le n$ write $\scrS_j$ for the tautological subbundle of rank $j$ on $\Grj$, with the convention that the Grassmannian parametrizes subspaces. Define
\begin{equation}\label{eq:incidence}
 \begin{split}
    I_j(D)&=\{(s,a,x,U)\in P\times\Grj\mid D(s,a,x)U=0\},\\
    \scrE_j&=M\boxtimes(\scrS_j^\vee)^{\oplus r}.
 \end{split}
\end{equation}
The first line denotes the zero scheme of the induced section of the rank-$rj$ bundle in the second line, omitting $s$ when $S$ is a point. The $G$-action fixes $U$. The $W_i$ in \eqref{eq:kernel} are fixed coordinate subspaces with this convention.

\begin{proposition}\label{prop:smooth}
A choice $D\in\mathcal P(k)$ can be made such that every $I_j=I_j(D)$ is smooth of codimension $rj$ in $P\times\Grj$. Each is projective over $k$ and surjects onto $S$. The restriction to $a=o$, with reduced scheme structure, is
\begin{equation}\label{eq:reduced}
                    \coprod_{i\ge j}Y_i\times_k\Gr(j,W_i).
\end{equation}
There are no points over $\Sigma-\{o\}$. Each $I_j$ has ample canonical bundle and dimension
\begin{equation}\label{eq:dim}
                  \delta+R+N+j(n-j)-rj .
\end{equation}
\end{proposition}

\begin{proof}
We check smoothness after extension to an algebraic closure. Outside the prescribed slices the variations of each entry generate its line bundle at every point, by Lemma~\ref{lem:invariant} and global generation of $\mathcal I_\Sigma L_A$. Since restricting linear functionals from the column space to a subspace $U$ is surjective, the variations of the section generate the fibre of $\scrE_j$. Thus over this ambient open the universal zero scheme is an affine bundle, locally a translate of the kernel of a surjection of vector bundles. It is smooth of dimension
\[
                 \dim\mathcal P+\delta+R+N+j(n-j)-rj.
\]
Generic smoothness in characteristic zero, applied to projection to $\mathcal P$, gives the required smoothness and dimension there for a general matrix. If the image is not dense we instead avoid its closure. No conclusion about zeros on the prescribed slices follows from this open calculation.

Over the other points of $\Sigma$ there are no zeros. Over $o$, equations \eqref{eq:kernel} and \eqref{eq:slices} give exactly the geometric points of \eqref{eq:reduced}. These products are reduced closed subschemes of the slice and their maps factor through the incidence equations. Equality of geometric point sets therefore proves the reduced statement. For a fixed geometric zero $(s,o,x,U)$, the derivatives in the $R$ directions of $A$ can be prescribed arbitrarily as a linear map
\[
                           T_o A\longrightarrow (\scrE_j)_{(s,o,x,U)}.
\]
Indeed take an invariant section nonzero at $(s,x)$ and use sections vanishing on $\Sigma$ with arbitrary derivatives at $o$. Vary the matrix entries independently and restrict the resulting functionals to $U$. The derivative of the section at a zero is intrinsic, so trivializations used to express this calculation do not affect rank.

Among maps from an $R$-space to an $rj$-space, failure of surjectivity has codimension $R-rj+1$. This follows, for instance, by choosing an annihilating line in the dual target, costing $rj-1$ parameters against $R$ equations, with a unique line in rank $rj-1$. Our inequality gives
\[
                      R-rj+1>\delta+N+j(n-j).
\]
The right side bounds the dimension available for $(s,x,U)$. Thus the incidence of rank failure on this slice has dimension strictly less than $\dim\mathcal P$. Its image is avoided on a dense open. For all $j$ at once we have obtained a nonempty open of the affine parameter space, defined over $k$. It has a $k$-point. At this choice the zero schemes are regular of the asserted codimension and smooth everywhere.

Projectivity follows from the ambient projective product. The maps $S\times Z\to I_j$ using $o$ and $W_j$ show surjectivity to $S$, and \eqref{eq:dim} is the dimension calculation. For adjunction let $\OO_{\rm Pl}(1)=\det\scrS_j^\vee$. The tangent bundle of the Grassmannian is the tensor of $\scrS_j^\vee$ with the tautological quotient, so its canonical bundle is $\OO_{\rm Pl}(-n)$. Thus
\begin{equation}\label{eq:adjunction}
        \can_{I_j}=
             \left((\can_P\otimes M^{rj})
                   \boxtimes\OO_{\rm Pl}(r-n)\right)|_{I_j}.
\end{equation}
The projective-space exponent is $drj-N-1>0$, and the parameter-line exponent when present is $erj-2>0$. On $A$ the canonical bundle is ample since it is the exterior product of the canonical bundles of curves of genus at least two. Finally $r>n$, with the Grassmannian factor harmless when $j=n$. This gives ampleness.
\end{proof}

For the line base each generic fibre is smooth by generic smoothness, and its dimension is \eqref{eq:dim} minus one once integrality is established. Adjunction there omits the parameter factor and gives the same positivity. All calculations apply to twists, since after extension to $K$ they have exactly the same equations. More explicitly, the linear action on the coordinates of $\PP^N$ descends to a $k$-vector space of dimension $N+1$. In a basis of that vector space the twisted matrix has entries over $k$, and its row and column spaces are unchanged. In particular the other two projective factors in \eqref{eq:incidence}, the line and the Grassmannian when present, remain split.

\section{Connectedness and the low-degree comparison}\label{sec:topology}

We need connectedness over an algebraic closure, control of finite \'etale covers and a comparison of Brauer groups. For $n=1$ the incidence is a smooth complete intersection of ample hypersurfaces. For a general $j$ the dual of the tautological bundle on $\Grj$ need not be ample. We give the comparison with an explicit bound that uses positivity only in the other directions.

\subsection{A topological lemma}
Let $P_0$ and $Q_0$ be connected smooth complex projective varieties. Let $M_0$ be ample on $P_0$ and $E_0$ a vector bundle of rank $e\ge1$ on $Q_0$. Put $X=P_0\times Q_0$ and let $Y$ be the nonempty smooth zero scheme of a section $\sigma$ of $M_0\boxtimes E_0$, of codimension $e$. Define
\[
                D_X=\dim_\C X,\qquad h=\dim_\C P_0-e+1 .
\]

\begin{lemma}\label{lem:morse}
If $h\ge4$, the inclusion $Y\subset X$ induces a bijection on connected components, an isomorphism on fundamental groups and an isomorphism on cohomology with any constant abelian coefficients in degrees zero, one and two.
\end{lemma}

\begin{proof}
We include the Morse theory argument to specify which positivity is used. Choose a smooth Hermitian metric of positive curvature on $M_0$, obtained from a projective embedding for a positive tensor power, and any Hermitian metric on $E_0$. On $X-Y$ let
\[
                              \phi=-\log\|\sigma\|^2 .
\]
This is a proper exhaustion bounded below. At a point with $Q_0$ coordinate fixed, express $\sigma$ locally in a frame of $M_0$ and an orthonormal basis of the fixed fibre of $E_0$. The restriction of the Levi form in the $P_0$ directions is the curvature form of $M_0$ minus the pullback of the Fubini--Study form by the tuple of $e$ holomorphic coefficients, viewed projectively. The latter has rank at most $e-1$. Hence the Levi form has at least $h$ positive eigenvalues on the full tangent space. This assertion is unaffected by the derivatives in mixed directions, since it exhibits a positive subspace of dimension $h$ in the $P_0$ directions alone.

The function $\|\sigma\|^2$ has nondegenerate positive Hessian in the normal directions at $Y$. Indeed the differential of $\sigma$ identifies the normal bundle with the restriction of the equation bundle. In particular there are no critical points sufficiently near $Y$ outside $Y$, and for sufficiently small $\epsilon>0$ the tube $\|\sigma\|^2\le\epsilon$ retracts to $Y$. These statements follow from the Morse--Bott local form and compactness. On the complementary compact manifold with regular boundary perturb $\phi$ to a Morse function, unchanged on a collar of the boundary, with no critical value at the boundary level. The perturbation can be arbitrarily small in the $C^2$ topology, so by compactness it preserves at least $h$ positive eigenvalues of the Levi form. We use the standard Morse approximation and handle theorems \cite{Milnor,Hirsch}.

At a critical point a negative real subspace $V$ of the Hessian has dimension at most $2D_X-h$. Otherwise the complex subspace $V\cap iV$ has complex dimension at least $\dim_\mathbb R V-D_X>D_X-h$. It meets a positive Levi subspace in a nonzero vector $u$. But the Levi form on $u$ is a positive scalar times the sum of the real Hessian on $u$ and on $iu$, both negative. This contradiction bounds the real Morse index.

Read the handles from the boundary of the tube into the complement, equivalently using the negative of the Morse function. Every index for this reversed filtration is at least $h$. Thus $X$ is obtained from the tube, up to homotopy, by attaching cells of real dimension at least $h$. No such attachment joins two components or changes the fundamental group. Relative cohomology vanishes below $h$, so the restriction on absolute cohomology is an isomorphism in degrees at most $h-2$. This proves the lemma.
\end{proof}

\subsection{Geometric consequences}
Apply Lemma~\ref{lem:morse} to \eqref{eq:incidence} over $\C$, using an embedding of $k$ into $\C$. Here $P_0=P_\C$, $Q_0=\Grj_\C$ in the sense of the complex Grassmannian, and $e=rj$. Inequality~\eqref{eq:R} gives
\[
                          \dim P_0-rj+1\ge R+N-rn+1>4.
\]
In particular $I_j$ is geometrically connected. Since it is smooth, distinct irreducible components over an algebraic closure would be disjoint, so it is geometrically integral. This also proves geometric integrality of all the twists.

For a line base, the generic fibre is smooth over $F$ and nonempty by the maps from $Z$. It is cut out on $(A\times\PP^N)_F\times\Grj_F$ with the parameter fixed. Here and below a field subscript on a Grassmannian means scalar extension. The dimension is the expected one by dominance of the integral total space. Embed $F$ into $\C$ by sending $s$ to a transcendental element over the image of $k$. Applying Lemma~\ref{lem:morse} with the parameter omitted gives geometric connectedness and hence geometric integrality of the generic fibre. This calculation also works after finite \'etale pullback along a geometrically connected cover of $A$. The pullback of $L_A$ remains ample, the rank is unchanged, and the preimage of the zero scheme remains smooth of the expected dimension. Nonemptiness follows from surjectivity of the finite \'etale cover.

The morphism $I_j\to S$ for $S=\PP^1$ is flat. Locally over a closed parameter the base ring is a discrete valuation ring, and the local rings of the dominant integral total space are torsion-free over it. To see that every fibre is geometrically connected, pass first to an algebraic closure of $k$. The direct image of the structure sheaf in Stein factorization is a finite algebra on the line. It is torsion-free by dominance and integrality, and has generic fibre the function field of the line by geometric integrality and properness of the generic fibre. Since the line is normal, this finite algebra is its structure sheaf. The assertion follows from the connected-fibre conclusion of Stein factorization \cite{Hartshorne}. The same applies to all forms, since their geometric families are isomorphic.

\subsection{Finite coefficients}
Write $X^{\rm amb}=P\times\Grj$ and let $X'$ denote one of the incidence schemes, possibly twisted, in its descended split ambient product. We allow in both a geometrically connected finite \'etale pullback on the factor $A$. The complex comparison theorem for finite \'etale covers and the comparison of \'etale cohomology with finite coefficients \cite{SGA1,Milne} give
\begin{align}
  \pi_1^{\et}(X'_{\ol k}) &\xrightarrow{\ \sim\ }
                              \pi_1^{\et}(X^{\rm amb}_{\ol k}), \label{eq:pi}\\
 H^i_{\et}(X^{\rm amb}_{\ol k},\mu_e)&\xrightarrow{\ \sim\ }
                    H^i_{\et}(X'_{\ol k},\mu_e)
                        \qquad(0\le i\le2,\ e\ge1). \label{eq:mu}
\end{align}
We use compatible geometric base points in \eqref{eq:pi}. These comparisons over $\ol k$ follow from the complex comparisons using invariance under extension of algebraically closed fields for smooth proper varieties. The displayed maps are the original restriction maps, so \eqref{eq:mu} is Galois equivariant. The group scheme $\mu_e$ becomes a constant coefficient system over an algebraic closure. This argument uses finite coefficients at every prime.

Projective spaces and split Grassmannians have trivial geometric fundamental group. One can see this over $\C$ from the cellular decomposition with a single zero-cell and no cells of real dimension one. Consequently the projection to $A$ induces an isomorphism of geometric fundamental groups. It also gives one on arithmetic fundamental groups by the exact sequences for geometrically connected varieties over $k$, with the same absolute Galois group on the right. This conclusion does not require a rational point of $X'$.

\begin{remark}
The geometric fundamental group here is infinite. Each factor curve has genus at least two, and the abelianization of its topological fundamental group has free rank $2g(C)$. Thus its profinite completion has finite quotients of arbitrarily large order. The projection of the product onto one curve has a section by the chosen origin, and \eqref{eq:pi} transfers these quotients to the incidence scheme.
\end{remark}

\section{Covers, Brauer groups and adelic lifts}\label{sec:covers}

We continue with the notation of Section~\ref{sec:topology}. Here the ground field is a number field. The geometric comparison was proved both for the original schemes and after geometrically connected finite \'etale pullback in the $A$ coordinate. This additional assertion is needed for the Brauer classes on twists of torsors.

\subsection{The category of covers}
The classification of finite \'etale covers by finite continuous sets for the fundamental group \cite[Expos\'e V]{SGA1} gives, from the arithmetic fundamental group calculation,
\begin{equation}\label{eq:covers}
                       \pi^*:\FEt(A)\xrightarrow{\ \sim\ }\FEt(X').
\end{equation}
For a geometrically connected finite \'etale $T\to A$ its pullback is geometrically connected by the geometric calculation. Equivalence \eqref{eq:covers} is given by the actual fibre product, so it preserves products, group actions, and the conditions expressing that an action defines a torsor. More explicitly, the pullback of any finite \'etale $k$-group scheme $\mathcal G$ to $X'$ is already the image of $\mathcal G_A$. By full faithfulness an action on a finite cover descends, as do the action axioms and the isomorphism used in the definition of a torsor. Surjectivity of a nonempty torsor over a connected base follows on either side.

For examples of geometrically connected covers of $A$ of unbounded degree with a $k$-point over $o$, put $J_C=\Pic^0(C)$ and let $b:C\to J_C$ be $x\mapsto[x-o_C]$. For a positive integer $d$ form
\[
                    C_d=C\times_{b,J_C,[d]}J_C .
\]
Multiplication by $d$ is finite \'etale of degree $d^{2g(C)}$ and zero gives a point over $o_C$. The cover is geometrically connected. Indeed over $\C$ the Abel--Jacobi map induces a surjection on integral first homology, by the description of the Jacobian as the torus of periods \cite{ACGH}. Its fundamental group is already abelian. Hence the action of $\pi_1(C(\C))$ on the fibre of the multiplication cover surjects onto the translation group of that fibre modulo $d$. This is transitive, proving connectedness. Pull back along one of the projections $A\to C$ to obtain the claimed covers.

\subsection{Brauer classes on a pulled-back incidence}
We use $\Br V=H^2_{\et}(V,\Gm)_{\rm tors}$, the cohomological Brauer group. Let $A'$ be $A$ or a geometrically connected finite \'etale cover of $A$, and write $X'_{A'}=X'\times_A A'$ and $P_{A'}^{\rm amb}=X^{\rm amb}\times_A A'$. We show the surjectivity
\begin{equation}\label{eq:Br}
                            \Br A'\longrightarrow\Br X'_{A'} .
\end{equation}
Only this direction is needed for evaluating the pairing.

\begin{lemma}\label{lem:brauer}
For every integer $e\ge1$, restriction induces an isomorphism
\[
       H^2_{\et}(P_{A'}^{\rm amb},\mu_e)
                       \xrightarrow{\ \sim\ } H^2_{\et}(X'_{A'},\mu_e).
\]
Moreover each class on the right is a sum of a pullback from $H^2_{\et}(A',\mu_e)$ and first Chern classes modulo $e$ of line bundles. In particular \eqref{eq:Br} is surjective.
\end{lemma}

\begin{proof}
Apply the Hochschild--Serre spectral sequences to the inclusion in the lemma. The map on their second pages is an isomorphism in the rows of geometric degree at most two by \eqref{eq:mu}. For clarity, the terms of total degree two are $(0,2),(1,1),(2,0)$. The differentials from $(0,2)$ can go only to $(2,1)$ and then $(3,0)$, and the only possible incoming differential to $(2,0)$ comes from $(0,1)$. The target $(3,0)$ at the third page has only been modified by $(1,1)$ at the second page. These terms and the differential from $(1,1)$ are all compared isomorphically. There is therefore an isomorphism on all graded pieces of total degree two and hence on the groups themselves. This argument does not require cohomological dimension two at real places.

Now project the split ambient product to $A'$. Its geometric fibre is a product of projective spaces and a split Grassmannian, omitting point factors. In degree one its cohomology with $\mu_e$ coefficients is zero. In degree two it is freely generated over $\Z/e$ by hyperplane classes and the Pl\"ucker class for a positive-dimensional Grassmannian. This follows from the cellular decomposition, or by comparison with integral cohomology over $\C$, where there is a unique Schubert divisor in the Grassmannian and no odd cohomology. These generators are restrictions of global line bundles, as the ambient factors are split. By proper smooth base change they give a basis of the degree-two direct image sheaf, which is therefore constant.

In the Leray spectral sequence for this projection, subtract the Chern classes of those line bundles with the required coefficients from a class of degree two. Its image in the term of fibre degree two is then zero. The term of bidegree $(1,1)$ vanishes, so the remaining class comes from $H^2_{\et}(A',\mu_e)$. This proves the second assertion after restriction. Finally the Kummer exact sequence
\[
          \Pic(V)/e\longrightarrow H^2_{\et}(V,\mu_e)
                             \longrightarrow \Br(V)[e]\longrightarrow 0
\]
is functorial and the Chern classes vanish on passage to $\Br(V)[e]$. Taking all $e$ proves \eqref{eq:Br}.
\end{proof}

\subsection{A fixed adelic point surviving all torsors}
For a proper smooth variety $V$ over $k$ denote by $V(\A_k)^{\Br}$ the adelic points orthogonal to $\Br V$ for the sum of local invariant pairings. Recall the \'etale Brauer--Manin set \cite{Skorobogatov,PoonenBook}
\[
 V(\A_k)^{\et,\Br}=
     \bigcap_{f:Y\to V}\ \bigcup_{\xi\in H^1(k,\mathcal G)}
              f^\xi\big(Y^\xi(\A_k)^{\Br}\big),
\]
where $f$ runs over torsors under finite \'etale $k$-group schemes $\mathcal G$ and $f^\xi$ denotes the twist. In characteristic zero finite group schemes are \'etale. We use the convention that twisting by a fibre torsor identifies the twisted fibre with a scheme of isomorphisms from that torsor.

\begin{proposition}\label{prop:bm}
Every adelic point of $X'$ whose image in $A$ is the constant adelic point $o$ belongs to $X'(\A_k)^{\et,\Br}$. Such adelic points exist on each twist in the construction.
\end{proposition}

\begin{proof}
Let $(x_v)$ have the asserted image. Given a torsor on $X'$, descend it to a torsor $Y\to A$ using \eqref{eq:covers}. Twist by its fibre $Y_o$ to obtain a $k$-point $o'$ over $o$ on the twist. Concretely, the sheaf of equivariant isomorphisms from the fixed torsor $Y_o$ to the fibres of $Y$ has the identity in the fibre at $o$. This also shows that twisting commutes with pullback to $X'$.

Take the connected component $A'$ containing $o'$. It is finite \'etale over $A$, and geometrically connected. Indeed the geometric components of a smooth connected scheme over $k$ form a transitive Galois set, and the point $o'$ fixes one of them. The points $(x_v,o')$ lie on $X'_{A'}$ and give an adelic lift to the twisted torsor. Every Brauer class on that torsor restricts on this component to a class from $A'$ by Lemma~\ref{lem:brauer}. Its evaluation is therefore the localization at each place of a single element of $\Br k$, obtained by evaluation at $o'$. Global reciprocity makes the sum of invariants zero. This works for every torsor with the same initial $(x_v)$.

For existence, use the summand $S\times Z$ and the constant coordinate space $W_j$ in the incidence at $o$. This gives a morphism $S\times Z\to X'$ defined over $k$ for every twist, since the action on the summand and on $W_j$ is trivial. Use any $k$-point of $S$ and the local points of Lemma~\ref{lem:local}. Properness ensures that these choices define an adelic point.
\end{proof}

In particular the argument gives the descent assertion in the number field theorem without asking for rational points on the original torsor above the prescribed adelic points. It uses a twist chosen separately for each torsor. It does not claim that the whole adelic set survives.

\section{Realization of the arithmetic prescriptions}\label{sec:counts}

We use the construction twice, with different input schemes. Each time the label $a$ chooses a twist of an incidence variety built from the union of the data for \emph{all} labels. Constructing separate incidence matrices for the different labels could give the right counts but would give no reason for the integral comparison.

\subsection{Number fields}
Let $D_1^{\rm in},\ldots,D_m^{\rm in}$ be the finite \'etale $k$-schemes denoted $D_a$ in \eqref{eq:finite}. We add the superscript here to avoid confusing them with the two matrices of Section~\ref{sec:incidence}. Use $S=\Spec k$, $n=1$ and the input
\[
                    Y_1=Z\ \sqcup\
                       \coprod_{b=1}^m(D_b^{\rm in}\times_k T_b).
\]
The action is trivial on each $D_b^{\rm in}$ and on $Z$. On $T_b=G/\rho_b(J)$ use the left permutation action. Let $X_a=I_1^{(a)}$ be the twist by \eqref{eq:twist}. Its projection to $A$ is defined over $k$.

\begin{proof}[Proof of Theorem~\ref{th:counts} apart from the cubic assertion]
Proposition~\ref{prop:smooth} and Section~\ref{sec:topology} give the geometric properties of $X_a$. The dimension is $R+N-r$, and $R$ can be increased arbitrarily. The fixed summand $Z$ maps to $X_a$ over $o$, giving zero-cycles of coprime degrees. Proposition~\ref{prop:bm} gives the adelic assertion.

Let $[L:k]\le B$. By Lemma~\ref{lem:frey} every $L$-point projects to $\Sigma$. The prescribed matrix is injective over $\Sigma-\{o\}$, so the image is $o$. The Grassmannian is a point. By \eqref{eq:reduced}, after twisting, all field-valued points of this slice lie on
\[
                    Z\ \sqcup\
                      \coprod_{b=1}^m (D_b^{\rm in}\times_k T_b^{(a)}).
\]
This description holds as a reduced scheme. Indeed it holds over an algebraic closure with the specified actions, and the components descend by the same action. A map from the spectrum of a field factors through the reduction. The first term has no $L$-point by Lemma~\ref{lem:local}. By Corollary~\ref{cor:orbits} the only surviving tag is the unique rational point of $T_a^{(a)}$. Its product with $D_a^{\rm in}$ gives a closed embedding into $X_a$ inducing exactly \eqref{eq:finite}. In particular, taking a union of $c_a$ rational points proves part~{\rm(1)} of the theorem with no extra multiplier.

For a finite \'etale $T\to A$, the equality of images in $A$ gives the natural bijection of sets
\begin{equation}\label{eq:covercount}
                     X_{a,T}(L)=D_a^{\rm in}(L)\times T_o(L)
                                      \qquad([L:k]\le B).
\end{equation}
The equivalence of cover categories is \eqref{eq:covers}. At each completion Corollary~\ref{cor:orbits} provides isomorphisms over $A$, so their pullbacks give the local isomorphisms over $T$. Finally Proposition~\ref{prop:cycles} with the units $u_bu_a^{-1}$ gives the natural isomorphisms in $\Cor_k$ and the integral Chow isomorphisms. This proves the assertions except for the simultaneous realization of the varieties by linear spaces.
\end{proof}

For example fix a quadratic field $E/k$ and $B\ge2$. One input $D_1^{\rm in}=\Spec E$ and another $D_2^{\rm in}=\Spec k\sqcup\Spec k$ give equal point counts over $E$. Over $k$ their counts are zero and two. More generally for finite \'etale inputs the point function in this degree range is
\[
           \#X_a(L)=\sum_{x\in |D_a^{\rm in}|}
                                      |\Emb_k(k(x),L)|.
\]
This is a count of field-valued points. A single closed point with a nontrivial separable residue extension can account for several such points. The bounded collection of closed points itself is exactly the embedded input scheme. Indeed the morphism giving a closed point of $X_a$ over its own residue field must factor through that embedding when the degree is at most $B$.

\subsection{Generic fibres over a line}
Now use the input of Theorem~\ref{th:function}. For each listed $E/F$ let $C_E$ denote the normalization of $S$ in $E$. This is an integral projective curve over $k$, finite over $S$, with generic fibre $\Spec E$. The curve need not be geometrically integral when $E$ contains an extension of the constants. Take one representative for each isomorphism class and the requested number of disjoint copies. The $i$th input scheme is
\[
                Y_i=
                 \coprod_{b=1}^m\ \coprod_E\
                 \coprod_{\nu=1}^{c_{b,i}(E)}
                              (C_E\times_k T_b).
\]
At $i=n$ also include the disjoint union of the two schemes $W$ and $S\times Z$ from Sections~\ref{sec:norms} and \ref{sec:arithmetic}. Their $G$-actions are trivial, as are the actions on the $C_E$. All actions preserve the maps to $S$.

Let $X_{a,j}=I_j^{(a)}$ for the resulting matrix and let $U_{a,j}$ be its generic fibre. There are incidence schemes for flags, obtained by requiring $D U=0$ for the largest member of the flag. Forgetting some members does not change the point of $P$, so these maps preserve the parameter. All the conditions are equivariant and therefore descend. We will see in Section~\ref{sec:cubic} that these flags are exactly flags of enlargements.

\begin{proof}[Proof of Theorem~\ref{th:function} apart from the cubic assertion]
The geometric assertions, including flatness and geometric connectedness of every fibre, follow from Proposition~\ref{prop:smooth} and Section~\ref{sec:topology}. The local isomorphisms are given by the same conjugator at every level and preserve all the base and flag maps. Proposition~\ref{prop:cycles} applied over $k$ gives the integral comparison of total spaces. For the generic fibres use the extension $K(s)/F$ and the same graph cycles. These give comparison isomorphisms over $F$ and the integral Chow isomorphisms. At any rational parameter where the relevant fibres are smooth one obtains the analogous comparison by applying the argument to those fibres.

The summands $W$ and $S\times Z$ lie at level $n$ and are fixed under twisting. The maps into $X_{a,j}$ use the origin $o$ and the coordinate $j$-space $W_j$ of \eqref{eq:kernel}. Proposition~\ref{prop:norm} gives lifts at every closed parameter. Lemma~\ref{lem:places} supplies the asserted generic local points and index. These lifts use smoothness on an open of the auxiliary scheme before mapping to the incidence scheme. They do not require smoothness of the map of the full incidence scheme at every closed parameter.

It remains to count the closed points. Let $L/F$ be finite of degree at most $B$. Any $L$-point of the generic incidence has its $A$ coordinate in $\Sigma$, by Lemma~\ref{lem:frey}. It therefore lies over $o$. The reduced slice \eqref{eq:reduced}, restricted to the generic point and twisted, has no points in this degree range coming from $W$ or $Z$. For the remaining terms projection to the coset scheme forces $b=a$ and imposes the one rational tag by Corollary~\ref{cor:orbits}. In particular all closed points in the stated degree range, with their residue fields, are precisely those in the same range on
\begin{equation}\label{eq:visible}
          \coprod_{i\ge j}\ \coprod_E\ \coprod_{\nu=1}^{c_{a,i}(E)}
                        \big(\Spec E\times_F \Gr(j,i)_F\big).
\end{equation}
In this expression $\Gr(j,i)$ is a Grassmannian for the fixed coordinate space $W_i$. To justify the assertion about residue fields, the indicated products embed as closed subschemes of the reduced slice. A closed point of the desired degree factors through one of them by applying the point argument to its own residue field. A closed immersion identifies residue fields at the image, so the description does not divide or multiply the degrees.

When $i=j$ the Grassmannian is a point and each copy contributes exactly one closed point with residue field $E$, independent of the number of embeddings into a larger field. When $i>j$, a necessary condition for a closed point with residue field isomorphic to $L$ is the existence of an $F$-embedding $E\hookrightarrow L$. Given such an embedding the Grassmannian has an affine cell of dimension $j(i-j)>0$ over $E$. In one coordinate take a primitive element $u$ of $L/E$ and set the others equal to zero. Varying $u$ by translation by any element of $E$ still generates $L/E$. This yields infinitely many closed points because there are only finitely many embeddings into $L$ for a fixed residue field of finite degree. There are at most countably many such points, since $F$ and its finite extensions are countable. This proves exactly \eqref{eq:profile}.
\end{proof}

\begin{example}
Take $n=2$ and on the first variety specify just one copy of $F$ at level two, with no entries at level one. On the second specify a single copy of $F$ at level one and none at level two. In the first diagram the generic fibre at level one has infinitely many closed points with each residue field in the range, because the \(F\)-rational two-dimensional direction contains a projective line of directions. In the second diagram the entire bounded-degree set at level one consists of one rational point. Both diagrams have lifts at every closed parameter at both levels. This illustrates why a statement about the existence of lifts at all algebraic parameters does not prescribe even the existence of a section on the top level.
\end{example}

\section{All enlargements on one rational cubic}\label{sec:cubic}

We prove a geometric realization statement specialized to the two constructions. Only finitely many fixed marks are needed. This allows a direct formula for the cubic using one block of auxiliary coordinates for each label.

For a finite dimensional $k$-space $V_0$, the projective space $\PP(V_0)$ parametrizes lines. A family of projective linear spaces of dimension $d$ over a scheme $T$ means the projectivization of a rank-$(d+1)$ subbundle of $V_0\otimes_k\OO_T$, with locally free quotient. Let $M=\PP(U_0)$ be fixed and contained in a cubic $V\subset\PP(V_0)$. A family of enlargements of $M$ by $j$ dimensions is determined by a rank-$j$ subbundle of $(V_0/U_0)\otimes_k\OO_T$. Its inverse image in $V_0\otimes_k\OO_T$ must have identically zero restricted cubic. The coefficients of this restriction on local bases define the closed scheme $E_j(V,M)$. In particular the condition is an identity of polynomials over $\OO_T$, including when $T$ has nilpotents.

\subsection{One quadratic presentation for each first incidence}
For each label let $D^{(a)}$ be the matrix after linear descent in the split ambient product of Section~\ref{sec:incidence}. The first incidence $X_{a,1}$, with $X_{a,1}=X_a$ in the number field theorem, lies in
\[
                               P\times\PP^{n-1}.
\]
It is defined there by the matrix equations $D^{(a)}(p)u=0$ linear in $u$. The letter $p$ here denotes a point of $P$, including the parameter coordinate when present. We claim there is an embedding of this product into a common projective space $\PP(F_0)$ such that the embedded $X_{a,1}$ is defined scheme-theoretically by quadrics for each $a$. The embedding on each $\{p\}\times\PP^{n-1}$ must still be linear.

Choose a closed immersion $P\hookrightarrow\PP^b$ with hyperplane bundle $H_P$. For sufficiently large $t$, $H_P^t\otimes M^{-1}$ is globally generated and sections of $H_P^t$ lift to homogeneous forms on $\PP^b$. The second assertion follows by vanishing of $H^1(\PP^b,\mathcal I_P(t))$. Multiply the matrix equations by a generating set of sections of $H_P^t\otimes M^{-1}$. The new equations impose exactly the same ideal sheaf on $P\times\PP^{n-1}$, since locally a generator is a unit after trivialization. Lift all their coefficients to forms of degree $t$ on $\PP^b$ and include homogeneous equations defining $P$. This gives a list of bidegrees $(t',e')$ with $e'=0$ or $1$.

Choose $h\ge2$ with $2h$ at least all first degrees for all the finite lists. Multiply each equation by all complementary monomials up to bidegree $(2h,2)$. On a standard chart with a coordinate of each factor invertible, one complementary monomial is a unit in the corresponding trivialization. Thus these multiples recover the ideal sheaf on every chart. Apply the Veronese embedding of degree $h$ to the first ambient projective space and then the Segre embedding with the second. Its coordinates are the products $z_I u_i$ where $z_I$ is a monomial of degree $h$ in the first coordinates. Every monomial of bidegree $(2h,2)$ is a product of two such coordinates, so the new equations are quadrics.

For completeness the ambient image is also cut out by quadrics. First impose the Segre minors on the matrix of coordinates $(z_Iu_i)_{I,i}$. On a chart with an entry invertible the minors express all columns as multiples of one column. Impose on each column the Veronese relations $z_I z_J=z_{I'}z_{J'}$ where the two products have the same underlying monomial. These quadrics generate the Veronese ideal. Indeed two products of degree-$h$ monomials representing the same monomial are related by exchanges of individual variables between factors, and each such exchange is a quadratic relation. The kernel of the monomial map is spanned by differences between products with the same image. The chart calculation therefore cuts out the ambient product scheme, and the lifted equations give the exact ideal sheaf of the incidence inside it.

We have obtained the asserted common vector space $F_0$ and, padding by zero quadrics if necessary, lists
\begin{equation}\label{eq:quadrics}
                  q_{a,1}(f),\ldots,q_{a,t_0}(f),\qquad f\in F_0 ,
\end{equation}
with a common $t_0\ge1$. The hyperplane bundle of the embedding on the product is $H_P^h\boxtimes\OO(1)$.

\subsection{Several marked spaces}
We give a cubic realizing any finite collection of lists \eqref{eq:quadrics}. Write $f$ for the coordinates of $F_0$ in a fixed basis. For each $a$ take a vector $b_a=(b_{a,1},\ldots,b_{a,t_0})$ of new coordinates. Use further coordinates $C=(C_1,\ldots,C_c)$ and put
\[
                           Y=(C,b_1,\ldots,b_m,f).
\]
Write $Y'$ for another copy with primed coordinates and let $d_0$ be the number of coordinates of $Y$. For every pair $a<b$ and every $1\le i\le t_0$ choose a distinct coordinate $N_{abi}$ among the $C$'s. For each slot $i$ of $Y$ outside $C$ choose a distinct squarefree quadratic monomial $M_i(C)$ in the $C$'s. These choices are possible for $c$ sufficiently large, since the number of slots outside $C$ is independent of $c$. The index $i$ for a slot in the following sums refers to its place in $Y$.

Write $q(f')$ for the same quadratic form in the primed coordinates and set
\begin{align*}
 Q_*={}&\sum_{a<b}\sum_{i=1}^{t_0} N_{abi}
                     (b_{a,i}b_{b,i}+b'_{a,i}b'_{b,i})\\
      &+\sum_{a=1}^m\sum_{i=1}^{t_0} b_{a,i}
                            (q_{a,i}(f)+q_{a,i}(f')) .
\end{align*}
Consider in $\PP^{2d_0-1}$ the cubic
\begin{equation}\label{eq:cubic}
 \begin{split}
 \mathcal C_\theta(Y,Y')={}&
       \sum_i Y'_i\big(Y_i^2+(Y'_i)^2\big)\\
   &+\theta\left(Q_*+
        \sum_{i\ {\rm outside}\ C}
                  Y'_i\big(M_i(C)+M_i(C')\big)\right).
 \end{split}
\end{equation}
For each $a$ the linear space $M_a$ with only $C,b_a$ free lies on this cubic. The $M_a$ all have dimension $c+t_0-1$, and for distinct labels they are distinct linear spaces.

\begin{lemma}\label{lem:directions}
For $\theta\ne0$ the one-step enlargement scheme at $M_a$ is the closed subscheme of $\PP(F_0)$ defined by the list \eqref{eq:quadrics} for that label. More generally, $E_j$ at that mark represents the rank-$j$ linear subspaces of $F_0$ on which all these quadrics vanish identically. This identification respects inclusion flags.
\end{lemma}

\begin{proof}
Over a test scheme work locally with a vector $\xi$ lifting a section of the quotient by the vector space of $M_a$. Restrict the cubic to a general vector of the mark plus $T\xi$, with $T$ a formal parameter. In the coefficient of $T$ the part independent of $b_a$ is
\[
                  \sum_{i\ {\rm in}\ C} C_i^2\,\xi_{Y'_i}
                 +\theta\sum_{i\ {\rm outside}\ C} M_i(C)\,\xi_{Y'_i}.
\]
Indeed the terms in $Q_*$ that have a first-order contribution involve one of the $b_a$ coordinates of the mark. The monomials displayed are pairwise distinct. Consequently all primed components of $\xi$ vanish.

The part linear in $b_a$ of the coefficient of $T$ is now
\[
                 \theta\sum_{b\ne a}\sum_{i=1}^{t_0}
                       N_{\min(a,b),\max(a,b),i}\, b_{a,i}\,\xi_{b_{b,i}} .
\]
The chosen distinct coordinate functions force every $\xi_{b_{b,i}}$ for $b\ne a$ to vanish. The components along $C,b_a$ may be subtracted by changing the lift. Thus the quotient direction is entirely in $F_0$. Conversely for such a direction the full restricted equation reduces to
\begin{equation}\label{eq:restrict}
                        \theta T^2\sum_{i=1}^{t_0}
                                            b_{a,i}q_{a,i}(\xi_f).
\end{equation}
All coefficient comparisons involve only units in $k$, so they hold over arbitrary base rings over $k$.

For a rank-$j$ subbundle apply the linear calculation to each local basis vector. Its image lands in the direct summand $F_0$, where it is still a subbundle because the quotient there is a direct summand of a locally free quotient. Substitute a general linear combination of the basis vectors for $\xi_f$ in \eqref{eq:restrict}. Vanishing as a polynomial in the coefficients of the combination is exactly the vanishing of the quadrics on the subbundle. These two operations give inverse identifications on all test schemes. The linear projection used to recover $F_0$ is the same at every rank, proving compatibility.
\end{proof}

\subsection{Smoothness and rationality of the cubic}
At $\theta=0$ the derivatives of the first sum in \eqref{eq:cubic} in a pair of coordinates $y,y'$ are $2yy'$ and $y^2+3(y')^2$. These vanish together only for $y=y'=0$ over an algebraic closure. Thus the cubic is smooth at this parameter. The closed incidence of singular points in projective space projects to a closed subset of the parameter line. We can choose $\theta\in k^\times$ outside it. Write $V$ for the resulting smooth cubic. It is geometrically integral, since in this dimension any two distinct projective hypersurface components meet and give singularities, and a repeated component is also singular.

Over a field containing $\iota$ with $\iota^2=-1$, the complementary linear spaces
\[
                           L_\pm:\quad Y'=\pm\iota Y
\]
lie on $V$. Every pair of quadratic terms inside a parenthesis in \eqref{eq:cubic} then sums to zero. Each space is $\PP^{d_0-1}$, and they are disjoint since the underlying vector spaces are complementary.

We verify rationality over $k$, including the case $\iota\notin k$. Over a splitting field, for a pair of vectors $u,v$ from the two complementary spaces the equation on the joining line has the form
\[
                        \mathcal C_\theta(su+tv)=st(sA(u,v)+tB(u,v)).
\]
Neither mixed coefficient is identically zero. If the term of degree two in $u$ were missing, all first derivatives would vanish along the first space, and similarly for the other coefficient. Hence on a dense open of $L_+\times L_-$ the third intersection point is defined and distinct from the endpoints. Projection of a general point of $V$ onto the two vector summands, followed by projectivization, recovers the unique pair of endpoints. This gives inverse birational maps. More explicitly the pairs with $A B\ne0$ give a family of distinct third points of dimension $2d_0-2=\dim V$, so the image is dense.

If the two spaces are defined over $k$ the product is rational. Otherwise they are exchanged by $\Gal(k(\iota)/k)$. The construction of the third point is symmetric in the two endpoints, and the inverse projection is equivariant for their exchange. The product descends to the restriction of scalars of $\PP^{d_0-1}_{k(\iota)}$ from $k(\iota)$ to $k$. This has a dense open given by the restriction of scalars of an affine chart, an affine space of dimension $2d_0-2$ in a $k$-basis of $k(\iota)$. Thus $V$ is $k$-rational in both cases.

\subsection{Identifying all the higher incidence schemes}
By Lemma~\ref{lem:directions} the higher enlargements correspond to projective $(j-1)$-planes lying on $X_{a,1}$ in the chosen embedding. We finish by checking that their full parameter schemes are the $X_{a,j}$ of Section~\ref{sec:counts}.

On a geometric projective $(j-1)$-plane the two pullbacks of the bundles $H_P$ and $\OO_{\PP^{n-1}}(1)$ have nonnegative degrees $u,v$ on a line for $j\ge2$. Since the composite embedding is linear, $hu+v=1$. Thus $u=0$ and $v=1$. The projection to $P$ is constant by very ampleness of $H_P$. For $j=1$ constancy on each projective fibre is automatic. We spell out why this calculation descends in a family.

Let $U$ be the rank-$j$ subbundle over a test scheme $T$ defining the family of linear spaces in $F_0$. The projection $p:\PP_T(U)\to P$ has image a point on each geometric fibre of $q:\PP_T(U)\to T$. Take an affine open of $P$ containing the image point of one such fibre. By properness of $q$, after shrinking around its base point the full inverse image lies over this affine open under $p$. On this neighbourhood the map $p$ factors uniquely through $T$, because $q_*\OO_{\PP_T(U)}=\OO_T$. The factorizations glue by uniqueness. This argument also handles nilpotent functions in $\OO_T$.

The resulting $T$-point of $P$ gives a line subbundle $\mathcal L$ of the first Veronese coordinate space. The linear family $U$ therefore lands in $\mathcal L\otimes_k k^n$ over $T$. To see the assertion on sheaves, the linear map from $U$ to the quotient by this summand restricts to zero on the tautological line over $\PP_T(U)$. In a local basis its coefficients are the coefficients of a zero linear polynomial, hence vanish. Tensoring by $\mathcal L^{-1}$ now gives a rank-$j$ subbundle of $\OO_T^n$. The original matrix equations are linear in this last factor. Their vanishing on the projectivized subbundle is precisely the equation $D^{(a)}U'=0$ for the recovered subbundle $U'$ of $\OO_T^n$. Conversely any point and subbundle satisfying that equation give the required projective linear family by tensoring back with $\mathcal L$. The constructions are inverse, are functorial, and force the same $P$ coordinate for all members of an inclusion flag. No enlargement with $j>n$ can occur.

We have proved that $E_j(V,M_a)=X_{a,j}$ as schemes, with the specified maps to the parameter line whenever it is present. The case $n=1$ gives the marked realization of $X_a$ in Theorem~\ref{th:counts}. This completes the proofs of both theorems.

\section{Scope of the comparisons}

We close with three clarifications on the strength of the statements.

First, a finite correspondence with nonnegative coefficients of degree one over an integral smooth source would have a very different effect on points. Indeed if it is finite and surjective over that source, total degree one forces a single prime component of multiplicity one and generic degree one. Its first projection is then finite birational to a normal variety and hence an isomorphism. Thus the correspondence is the graph of a morphism. If both it and its inverse had this property, the graph identities would imply an isomorphism of varieties. For two different point counts in Theorem~\ref{th:counts} this is impossible. In the construction the degree of the correspondence on the geometrically integral original varieties is one by augmentation, and the use of signed coefficients is indispensable. The motive isomorphism asserts no compatibility with an effective cone of zero-cycles.

Second, the comparison of all covers uses a fixed identification through $A$. Formula~\eqref{eq:covercount} shows the role of the fibre at $o$. A cover without a point over $o$ in the field being tested can make all the counts zero. Conversely covers pointed at $o$ preserve the distinction of the counts even as their degrees increase. The result does not prescribe counts independently for different covers of one $X_a$.

Finally, each bound $B$ gives a new construction. The Galois splitting field must have degree greater than $B$ if any two prescribed counts differ, since the twists become isomorphic over that field. The construction cannot use one fixed family with different counts preserved over every finite extension. In the function field version every generic point of bounded degree is confined to the prescribed slice by the symmetric-power argument, whereas points on a closed fibre can use the norm equation. That equation makes no assertion about the number of local or specialized lifts. No Picard rank one condition is imposed on the varieties.

\end{document}